\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[margin=28mm,top=28mm,bottom=28mm,headheight=15pt]{geometry}
\usepackage{fancyhdr}
\usepackage[hidelinks,pdfauthor={Sultan Zhanakhmetov},pdftitle={Critical Values of Euler Polynomials}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\OO}{\mathcal O}
\newcommand{\res}[1]{\overline{#1}}

\newcommand{\disc}{\operatorname{disc}}

\usepackage{booktabs}
\newcommand{\mc}[1]{\pmod{#1}}
\newcommand{\FF}{\mathbb F}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Critical Values of Euler Polynomials\par}
\vspace{12pt}
{\large Sultan Zhanakhmetov\par}
\vspace{4pt}
{\small\href{mailto:sultan.zhanakhmetov@gmail.com}{\texttt{sultan.zhanakhmetov@gmail.com}}\par}
\vspace{7pt}
24 December 2026
\end{center}
\begin{abstract}
We classify all coincidences among the critical values of the Euler polynomials over the complex numbers. In odd degree at least three, every Euler polynomial except $E_5$ is Morse. In even degree, distinct critical points have the same value exactly when their sum is one. The only degenerate critical points occur for $E_6$. The proof uses dyadic expansions. In odd degree the first digits reduce a possible collision to two congruence classes modulo $504$, resolved by a finite calculation in an unramified extension of degree six. In even degree we recover a residue class up to reflection from the critical value using a quadratic extension and the difference of conjugate values. We determine the exact minimum number of simple roots among all constant translates, compute the monodromy groups, and give applications to difference curves, alternating power sums and Diophantine equations.
\end{abstract}
\noindent{\small\textbf{2020 Mathematics Subject Classification.} 11B68, 11S05, 12D10, 11D41.\\
\textbf{Keywords.} Euler polynomials, critical values, dyadic valuations, monodromy.}

\section{Introduction}
Define the monic Euler polynomials by
\[
 \frac{2e^{Xz}}{e^z+1}=\sum_{m\ge0}E_m(X)\frac{z^m}{m!}.
\]
A critical point is a zero of the derivative. It is simple if the second derivative is nonzero there. A polynomial of degree $d\ge2$ is Morse if it has $d-1$ simple critical points with pairwise distinct values. All points and values in the following statement are complex.

\begin{theorem}\label{main}
Let $m\ge2$. For distinct critical points $\alpha,\beta$ of $E_m$, equality $E_m(\alpha)=E_m(\beta)$ holds if and only if one of the following conditions holds.
\begin{enumerate}
\item The degree $m$ is even and $\alpha+\beta=1$.
\item We have $m=5$ and $\alpha,\beta$ are the two roots of $X^2-X-1$.
\end{enumerate}
All critical points are simple except for the two roots of $X^2-X-1$ for $m=6$, each of multiplicity two in $E_6'$.
\end{theorem}

The identities
\[
 E_m'=mE_{m-1},\quad E_m(1-X)=(-1)^mE_m(X),\quad
 E_m(X+1)+E_m(X)=2X^m
\]
follow by differentiation, substitution of $-z$, and addition of generating functions, respectively. Thus reflection forces the even-degree coincidences. The content of the theorem is that there are no others in even degree and just one unordered pair in all odd degrees.

\subsection{Relation to earlier work}
Brillhart's multiple-root theorem \cite{Br}, also stated in \cite[Lemma 1(vii)]{Ra}, says that among the Euler polynomials only $E_5$ has a multiple zero. Applied to the derivative, this settles the assertion about multiplicities. It leaves open the comparison of values at different points. Rakaczki \cite[Theorem 1]{Ra} proved that $E_m(X)+b$ has at least three simple zeros for $m\ge7$. See also Gy\H{o}ry and Pint\'er \cite{GP} for shifted Bernoulli and Euler polynomials. We obtain sharp minima of $m-2$ and $m-4$ in odd and even degrees, respectively, for $m\ge7$.

Kreso and Rakaczki \cite{KRak} classified polynomial decompositions of Euler polynomials and studied equations involving alternating power sums. We recover the decomposition result from monodromy. In the discussion following Theorem 5.8 of \cite{KT}, Kreso and Tichy considered the condition that no critical value occur at more than two distinct critical points for the Bernoulli and Euler families. Theorem~\ref{main} establishes this condition for Euler polynomials and identifies the points in every exceptional fiber. The companion preprints \cite{Z,ZE} treat Bernoulli polynomials. No result from those preprints is needed here.

\subsection{Proof strategy}
We embed the algebraic critical points in a dyadic field. In odd degree all critical points are unramified. The first two digits of a critical value recover an ordered pair of powers. Subtracting their exact lifts before division by the degree parameter gives a further invariant, even when that parameter is highly divisible by two. The remaining finite calculation is given in Section~\ref{cert} and reproduced by the accompanying certificate.

In even degree the critical points can be ramified. We first compare points in one residue class, then distinguish classes by extracting invariants from the common value. A separate Newton polygon controls the points of negative valuation. Sections~\ref{fibres}--\ref{applications} give consequences. The supplementary tests in Section~\ref{tests} are independent of the proof.

\section{Local normalization}
Fix an embedding of $\overline{\Q}$ in $\overline{\Q}_2$. It suffices to work there because all the critical points are algebraic. Normalize the valuation by $v(2)=1$ and set $v(0)=+\infty$. Write $K=\Q_2^{\rm nr}$ for the maximal unramified extension and $\OO$ for its valuation ring. This henselian field has value group $\mathbb Z$ and residue field $\overline{\F}_2$. The valuation extends uniquely to the algebraic closure. A bar denotes reduction of any integral element, including in a ramified extension. We write $[b]$ for the Teichm\"uller representative in $\OO$, with $[0]=0$. Congruences modulo a nonzero integer $d$ mean valuation at least $v(d)$ for the difference, coefficientwise for polynomials.

Put $G_0=0$, $G_j=jE_{j-1}$ for $j\ge1$, and $D_j(X)=(X+1)^j-X^j$ for $j\ge0$. With $B_j(X)$ defined by $ze^{Xz}/(e^z-1)$ and $B_j=B_j(0)$, comparison of generating functions gives
\[
 G_j(X)=2^j\bigl(B_j((X+1)/2)-B_j(X/2)\bigr)
 =\sum_{\ell=0}^j 2^\ell\binom j\ell B_\ell D_{j-\ell}(X). \tag{1}
\]
Indeed the difference of the two generating functions after scaling is $2ze^{Xz}/(e^z+1)$. We will repeatedly use
\[
 G_j'=jG_{j-1},\qquad [Z^i]G_j(x+Z)=\binom ji G_{j-i}(x)\quad(0\le i\le j).
\]

\begin{lemma}\label{trunc}
The polynomials $G_j$ are dyadically integral. For $j\ge1$,
\[
 G_j\equiv D_j-jD_{j-1}+\frac{j(j-1)}3D_{j-2}
 -\frac{j(j-1)(j-2)(j-3)}{45}D_{j-4}\mc{8j}. \tag{2}
\]
where negative indices are omitted. In particular,
\[
 G_j\equiv
 \begin{cases}
 D_j,&j\ \text{even},\\
 X(X+1)D_{j-2},&j\ge3\ \text{odd}.
 \end{cases}\qquad G_1=1. \tag{3}
\]
\end{lemma}
\begin{proof}
We have $B_1=-1/2$, $B_\ell=0$ for odd $\ell>1$, and $v(B_\ell)=-1$ for positive even $\ell$ by von Staudt--Clausen. These valuations give integrality in (1). For even $\ell\ge6$ use $\binom j\ell=(j/\ell)\binom{j-1}{\ell-1}$ to bound the valuation of the scalar by $v(j)+\ell-1-v(\ell)\ge v(j)+3$. Substituting $B_2=1/6$ and $B_4=-1/30$ proves (2). Modulo two only $D_j-jD_{j-1}$ remains. For odd $j\ge3$, expanding this difference in characteristic two gives $X(X+1)D_{j-2}$.
\end{proof}

\paragraph{Small degrees.}
Writing $L=X^2-X-1$, direct expansion gives
\[
 E_4=X(X-1)L,\qquad E_5=(X-1/2)L^2,\qquad E_6=1+L^3.
\]
At $0,1$ the values of $E_5$ are $-1/2,1/2$, and the roots of $L$ give zero. For $E_6$ the roots of $L$ give one and the center gives $-61/64$. Together with Brillhart's theorem this proves the multiplicity statement and handles both exceptions.

\section{Odd degree: recovering an ordered pair}
Let $m=r-1$ be odd, $r\ge4$. We compare $G_r$ at the zeros of $G_{r-1}$. By (3) the latter polynomial reduces to $X(X+1)D_{r-3}$. Besides $0,1$, its roots correspond to $\eta=b/(b+1)$ with $\eta^{r-3}=1$ and $\eta\ne1$. Since $r-3$ is odd these give $r-4$ distinct roots. The leading coefficient $r-1$ is a unit. Thus all $r-2$ critical points lie in $\OO$ and each residue has a unique lift by Hensel's lemma.

\subsection{The first two digits}
Let $b=\bar\alpha$, $c=b+1$, $A=[b]$, $C=[c]$ for a critical point $\alpha$. We claim that
\[
 G_r(\alpha)\equiv C^r-A^r\mc4. \tag{4}
\]
Even powers of arguments congruent modulo two in $\OO$ agree modulo four. When $4\mid r$ all corrections in (2) vanish modulo four. When $r\equiv2\pmod4$, the terms in $D_{r-1}$ and $D_{r-2}$ cancel because their reductions after division by two agree. Indeed $D_{r-1}(b)+D_{r-2}(b)=bcD_{r-3}(b)=0$ in characteristic two. The correction of index four vanishes as well.

For any residues $x,y$,
\[
 [x]+[y]\equiv[x+y]+2[\sqrt{xy}]\pmod4.
\]
To see this, square $[\sqrt x]+[\sqrt y]$, congruent to $[\sqrt{x+y}]$ modulo two. The sign of the cross term is immaterial modulo four. Hence $[x]-[y]$ modulo four determines $s=x+y$ and the next digit $d=\sqrt{xy}+y$. When $s\ne0$, $d^2=ys$ recovers $y$, then $x$. Applied to $(x,y)=(c^r,b^r)$ this separates $b=0,1$ both from one another and from every other residue, since exactly one entry is zero.

For $bc\ne0$ put
\[
 t=bc,\quad u=b^{r-3}=c^{r-3},\quad U=[u]=A^{r-3}=C^{r-3}.
\]
Thus $b^r+c^r=u(1+t)$ and $b^rc^r=u^2t^3$. Use primes for data of a second critical point with equal value. If $t=1$ then $t'=1$ as well. The two possible distinct residues are interchanged by adding one. Uniqueness of lifting and reflection force the points to be $\alpha,1-\alpha$. Antisymmetry forces their value to be zero, so they are multiple zeros of $E_m$. This is precisely the exception already treated for $m=5$.

From now on $t,t'\notin\{0,1\}$. Recovery of the ordered pair and division of its product by the square of its sum give
\[
 b^r=b'^r,\qquad c^r=c'^r,\qquad
 \frac{t^3}{(1+t)^2}=\frac{t'^3}{(1+t')^2}. \tag{5}
\]
If $t=t'$, the roots of $X^2+X+t$ show that $b'=b$ or $b'=c$. The latter would interchange two unequal entries. Thus $b'=b$ and the points coincide.

\subsection{The lift digit}
Write $\alpha=A+2h$, $\alpha+1=C+2k$, $\rho=\bar h$, $q=\bar k$ and $\varepsilon=(r/2-1)\bmod2$. The addition rule gives $q=\rho+\sqrt b$ and $A+C\equiv1+2[\sqrt t]\pmod4$. Expand (2) at index $r-1$ and divide by $U$. The term involving $D_{r-3}$ vanishes modulo four since its coefficient is even and its residue factor is zero. The term involving $D_{r-5}$ has coefficient divisible by four when present. The power $r-2$ is even. We obtain
\[
 0\equiv C^2-A^2-(r-1)(C-A)+2(Ck-Ah)\mc4.
\]
Factoring the constant part as $(C-A)(C+A-r+1)$ and dividing by two gives
\[
 0=\varepsilon+\sqrt t+cq+b\rho,\qquad
 \boxed{\rho=\sqrt t+\varepsilon+c\sqrt b.} \tag{6}
\]

\subsection{A normalized difference}
Set $L_*=(G_r(\alpha)-C^r+A^r)/(rU)$. The bound
$v(2^j\binom rj)\ge v(r)+j-v(j)$ gives integrality of the contribution from $D_r$ after subtraction. The remaining terms are integral after division by $r$ by (2). Modulo four we need only the first two powers of the increments in $D_r$ and the first power in $D_{r-1}$. In $D_{r-2}$ evenness of the exponent removes all increments. In the order of (2) the four contributions to $L_*$ are
\[
\begin{aligned}
 L_0&\equiv 2(C^2 k-A^2 h)+2(r-1)(Ck^2-Ah^2),\\
 L_1&\equiv -C^2+A^2-2(Ck-Ah),\\
 L_2&\equiv (r-1)(C-A)/3,\\
 L_4&\equiv 2\varepsilon[1/t]\pmod4 .
\end{aligned}
\]
Here $D_{r-4}(\alpha)/U$ has residue $1/c+1/b=1/t$, and the coefficient after division by $r$ is congruent to $2\varepsilon$ modulo four. The constant part of $L_1+L_2$ is $(C-A)((r-1)/3-C-A)$. It is even and after division by two reduces to $r/2+\sqrt t$. The terms containing $h,k$, divided by two, reduce to
\[
 (c^2+c)q+(b^2+b)\rho+cq^2+b\rho^2
 =t\sqrt b+\rho^2+t.
\]
By (6), $\rho^2=t+\varepsilon+c^2b$. Since $\sqrt t=b+\sqrt b$ we have $c^2b+t\sqrt b=t(1+\sqrt t)$. Using $r/2+\varepsilon=1$ in the residue field gives
\[
 \boxed{\res{\frac{G_r(\alpha)-C^r+A^r}{2r}}
 =u\left((1+t)(1+\sqrt t)+\frac{\varepsilon}{t}\right).} \tag{7}
\]
The powers $A^r,C^r$ agree exactly with the corresponding primed lifts by (5) and multiplicativity. Thus equal critical values imply equal left sides in (7). Dividing the right sides by the common nonzero sum $u(1+t)$ and cancelling one gives
\[
 \sqrt t+\frac{\varepsilon}{t(t+1)}
 =\sqrt{t'}+\frac{\varepsilon}{t'(t'+1)}. \tag{8}
\]

\subsection{Elimination in characteristic two}
If $\varepsilon=0$, (8) gives $t=t'$. Suppose $\varepsilon=1$ and $t\ne t'$. Put $s=t+t'$ and $p=tt'$. Clearing denominators in (5) gives $s(s^2+p+p^2)=0$, so $p^2+p=s^2$. From (8) we get
\[
 \sqrt s=\frac{s^2+s}{p(1+s+p)},\qquad
 p^2(1+s+p)^2=s(s+1)^2.
\]
Now $(1+s+p)^2=1+p$ and $p^2(1+p)=ps^2$. Cancelling $s\ne0$ yields $p=s+s^{-1}$. Substituting this in $p^2+p=s^2$ and multiplying by $s^2$ gives $1+s^3+s=0$. Since $s^{-1}=s^2+1$, we have
\[
 p=s+s^{-1},\qquad s^3+s+1=0,\qquad t^2+st+s^2+s+1=0.
\]
In particular $t^6+t+1=0$. Indeed, modulo the last two relations, $t^3=(s+1)t+s^2+1$ and squaring gives $t^6=t+1$.

\section{The finite certificate in odd degree}\label{cert}
\subsection{Reduction to two exponents}
Use $\F_{64}=\F_2[\theta]$ with $\theta^6+\theta+1=0$. The polynomial has no linear factor and its gcd with each of $X^4-X$ and $X^8-X$ is one, excluding factors of degrees two and three. Thus all six possible $t$ are conjugate. We may take $t=\theta$ by Frobenius, which lifts to an automorphism of the unramified extension. The two solutions of $b^2+b=t$ differ by one. Reflecting both points preserves the equality of values. We may therefore choose $b=\theta+\theta^2+\theta^5$, whose square plus itself is $\theta$.

Since $s^3+s+1=0$, we have $s\in\F_8$. The roots $t,t'$ of the quadratic $X^2+sX+s^2+s+1$ are interchanged by the eighth power map, as $t\notin\F_8$. Thus $t'=t^8$ and $b'=b^8$ or $b^8+1$. Reduction by $\theta^6=\theta+1$ gives $(b/c)^{21}=1$ while the third and seventh powers are different from one. Since $(b/c)^{r-3}=1$, we need $r\equiv3\pmod{21}$.

Represent $\sum_{i=0}^5 e_i\theta^i$ by the integer $\sum_{i=0}^5e_i2^i$, $e_i\in\{0,1\}$. Repeated multiplication in the same basis gives
\[
\begin{array}{c|rr|rr}
r\bmod63 & b^r & c^r & b^{8r} & c^{8r}\\\hline
3&43&40&51&62\\
24&51&62&43&40\\
45&24&22&24&22
\end{array}
\]
Only the last row satisfies (5), and only for $b'=b^8$. As $\varepsilon=1$ we have $4\mid r$. The combined conditions give $r\equiv108\pmod{252}$, hence $r\equiv108$ or $360\pmod{504}$.

\subsection{Uniform precision for arbitrarily large valuations}
For a fixed unit $y=A+2h$ of the unramified extension of degree six, with $A=[\bar y]$, expand
\[
 \frac{y^r-A^r}{r}=\sum_{j\ge1}\frac{2^j}{j}\binom{r-1}{j-1}A^{r-j}h^j .
\]
All terms with $j\ge5$ vanish modulo eight because $j-v(j)\ge3$. Before the factors $A^{r-j}h^j$, the first four coefficients are
\[
 2,\quad 2(r-1),\quad 4(r-1)(r-2)/3,\quad
 2(r-1)(r-2)(r-3)/3.
\]
They depend modulo eight only on $r\bmod8$. Powers of $A$ depend only on $r\bmod63$. Also $y^{63}\in1+2\OO$, so $y^{504}\equiv1\pmod8$ by squaring. Apply the expansion to $x$ and $x+1$ for any fixed lift $x$ of $b$ or $b'$ in this extension. The other three coefficients of (2), after division by $r$, are polynomials in $r$ with odd denominators. Consequently
\[
 \frac{G_r(x)-[\bar x+1]^r+[\bar x]^r}{r}\pmod8
\]
depends only on $r\bmod504$. This argument takes the quotient before truncation and uses no upper bound on $v(r)$.

By (2) the same periodicity holds for $G_{r-1}(x)$ modulo four, without division. Its simple root in a specified residue class therefore has the same lift modulo four throughout each progression. For the exact lift $\alpha$ and a representative $a\equiv\alpha\pmod4$, the linear term of $G_r$ vanishes at $\alpha$. The term of order $j\ge2$ has valuation at least $v(r)+2j-v(j)\ge v(r)+3$. Thus $G_r(a)\equiv G_r(\alpha)\pmod{8r}$. Because the Teichm\"uller powers cancel exactly between the two points, a nonzero difference modulo $8r$ at one representative excludes equality throughout its progression.

\subsection{The last digit}
Lift $\theta$ to a root $T$ of $T^6+T+1=0$ in characteristic zero. In the basis $1,T,\ldots,T^5$, take
\[
 a=(0,1,3,0,0,3),\qquad a'=(2,0,0,2,1,3).
\]
They reduce to masks $38$ and $48$. For the two exponents, the complete checks, with all entries reduced in this basis, are
\[
\begin{array}{c|cc|c|c}
r&G_{r-1}(a)\bmod4&G_{r-1}(a')\bmod4&2^{v(r)+3}&
 G_r(a)-G_r(a')\bmod 2^{v(r)+3}\\\hline
108&0&0&32&16(T^3+T^4)\\
360&0&0&64&32
\end{array}
\]
Here is an explicit algorithm for the entries. Put $e_j=G_j(0)$. The generating series multiplied by $1+e^z$ equals $2z$, so
\[
 e_0=0,\quad e_1=1,\qquad
 e_j=-\frac12\sum_{i=1}^{j-1}\binom ji e_i\quad(j\ge2).
\]
These are integers by induction using dyadic integrality. For index $n$ and argument $x$, start with $V=0$. For $j=1,\ldots,n$ successively replace $V$ by $xV+\binom nj e_j$. At each step reduce powers in descending order by $T^i=-T^{i-5}-T^{i-6}$ for $i\ge6$ and reduce coefficients modulo the stated modulus. The final result is $G_n(x)$ by its Taylor expansion at zero.

The accompanying \texttt{Euler-Dyadic-Certificate.py} also enumerates the ordered candidates without fixing $t$ or reflecting $b$. It finds exactly the twelve triples $(b,b^8,45)$ with $b^2+b$ a root of $X^6+X+1$. For each it lifts a binary representative $x$ by adding twice a lift of $\overline{G_{r-1}(x)/2}/b^{r-3}$, since $G_{r-1}'(x)$ reduces to $b^{r-3}$. It checks both critical equations and both nonvanishing tests. The two displayed nonzero remainders and the periodicity argument finish the odd-degree proof.

\section{Even degree: integral critical points}\label{integral}
Write $N=2^aw=Mw$, where $M=2^a$, $a\ge1$ and $w$ is odd. Use
\[
 H=G_N=N E_{N-1},\qquad G=G_{N+1}=(N+1)E_N,\qquad G'=(N+1)H .
\]
We exclude $N=6$, which was settled explicitly. By Brillhart's theorem $H$ has only simple roots. We use the symbol $\delta$ below for a finite valuation that need not be integral.

\subsection{Taylor coefficients in a residue class}
\begin{lemma}\label{coeff}
Integral zeros of $H$ reduce to the $w-1$ possible residues $b\ne0,1$ satisfying $((b+1)/b)^w=1$. For such a residue let
\[
 c=b+1,\qquad t=bc,\qquad U_0=b^N=c^N.
\]
For any integral lift $y$ of $b$, $\overline{G(y)}=U_0$. Write $h_j=[Z^j]H(y+Z)$ and $g_j=[Z^j]G(y+Z)$. For $j=2^i$, $1\le i\le a$, we have
\[
 v(h_j)=a-i,\qquad
 \res{h_j/2^{a-i}}=U_0/t^j,\qquad
 \res{g_j/h_j}=A_j=b+c^j. \tag{9}
\]
\end{lemma}
\begin{proof}
By (3), $H$ reduces to $D_w^M$. The map $b\mapsto(b+1)/b$ identifies the zeros of $D_w$ with the nonidentity $w$-th roots of unity. If $w=1$ there are no integral points. In treating integral classes we therefore have $w\ge3$, $N>M$. By (3),
\[
 \res{G(y)}=bc(b^{N-1}+c^{N-1})=U_0.
\]
For $1\le j\le M$ and $2\le j\le M$, respectively,
\[
 v\binom Nj=a-v(j),\qquad
 v\binom{N+1}j=a-v(j(j-1)).
\]
Indeed $\binom{N-1}{l}$ is odd for $0\le l<M$ since the last $a$ binary digits of $N-1$ are ones. Extract $N/j$ and $N(N+1)/(j(j-1))$ from the respective coefficients. This gives lower bounds for the valuations of $h_j,g_j$ since the remaining polynomial factors are integral.

For $j=2^i$, the reduction of $G_{N-j}(y)$ is $U_0(b^{-j}+c^{-j})=U_0/t^j$, as $b^j+c^j=1$. For $G_{N+1-j}(y)$, (3) gives $tU_0(b^{-1-j}+c^{-1-j})$. Multiplying this by $t^j/U_0$ yields $b^{j+1}+c^{j+1}=b+c^j$. The quotient of binomial coefficients $(N+1)/(N+1-j)$ reduces to one, proving (9).
\end{proof}

It will suffice to recover $t$ from the value. Indeed $X^2+X=t$ then recovers the residue up to adding one. Reflection of the second point, if necessary, puts both points in the same residue class without changing their values. We first show that distinct points in one class cannot have the same value.

\begin{lemma}\label{distance}
Let $\alpha,\alpha+D$ be distinct roots of $H$ reducing to $b$. Set $d=v(D)>0$ and $\delta=v(G_{N-1}(\alpha))$. Then either $d=1+\delta$ or $d=2^{-i}$ for $1\le i<a$. In these cases, respectively,
\[
 v\big(G(\alpha+D)-G(\alpha)\big)=
 \begin{cases}
 a+1+3\delta,&d=1+\delta,\\
 a-i+1,&d=2^{-i}.
 \end{cases} \tag{10}
\]
\end{lemma}
\begin{proof}
Take $y=\alpha$. Then $h_0=g_1=0$ and $v(h_1)=a+\delta<\infty$ because $H'(\alpha)\ne0$. In the equation $\sum h_jD^j=0$, the candidates for the minimum valuation are
\[
 a+\delta+d,\qquad a-i+2^id\quad (1\le i\le a).
\]
Indeed an odd $3\le j\le M$ gives at least $a+jd>a-1+2d$. For even $j\le M$ not a power of two, put $i=v(j)$. Its bound $a-i+jd$ exceeds $a-i+2^id$. For $j>M$ we have $jd>Md$. The successive differences in the displayed list are $d-1-\delta$, then $-1+2^id$ for $1\le i<a$. They strictly increase. A minimum must occur at least twice, giving precisely the asserted possibilities.

\smallskip\noindent\emph{Case $d=1+\delta$.}
Since $g_2=N(N+1)G_{N-1}(\alpha)/2$, the quadratic term of the value difference has valuation $a-1+\delta+2d$. For $3\le j\le M$ the excess over this is at least
\[
 (j-2)d+1-\delta-v(j(j-1))
 =j-1-v(j(j-1))+(j-3)\delta>0.
\]
Only one of two consecutive integers is even, so $2^{v(j(j-1))}\le j<2^{j-1}$. For $j>M$ the excess is at least
\[
 (M-1)d-(a-1+\delta)=M-a+(M-2)\delta>0.
\]
This includes $M=2$. The quadratic term is uniquely minimal and gives the first line of (10).

\smallskip\noindent\emph{Case $d=1/k$, $k=2^i$.}
For $H$ indices $k,2k$ alone give the minimum $L=a-i+1$. At powers of two the lower bounds for $G$ are the same. For a nonpower $2\le j\le M$ write $l=v(j(j-1))$. Then $j>2^l$, so $a-l+jd>a-l+2^ld\ge L$. For $j>M$, $jd>M/k=2^{a-i}\ge a-i+1$. The equation for $H$ gives residue $-1$ for $h_{2k}D^{2k}/(h_kD^k)$. Hence by (9)
\[
 \res{\frac{G(\alpha+D)-G(\alpha)}{h_kD^k}}
 =A_k-A_{2k}=c^k+c^{2k}=t^k\ne0.
\]
This argument includes the possibility that one of $A_k,A_{2k}$ vanishes. It gives the second line of (10).
\end{proof}

\subsection{A center for each residue class}
Put $x=1/([c/b]-1)$ and $U=x^N=(x+1)^N$. Indeed $\bar x=b$, $x+1=[c/b]x$ and $[c/b]^N=1$. Since $x/[b]\in1+2\OO$, squaring $a$ times and raising to the odd power $w$ gives $U\equiv[U_0]\pmod{2N}$.

\begin{lemma}\label{center}
At this center one has
\[
 \res{\frac{H(x)}{NU}}=\frac{t+1}{t^2},\qquad
 G(x)\equiv U\mc N,\qquad
 \res{G_{N-1}(x)/U}=\frac{t+1}{t^2}. \tag{11}
\]
The last residue is unchanged if $x$ in $G_{N-1}$ is replaced by any integral lift of $b$.
\end{lemma}
\begin{proof}
For $H$ in (2), $D_N(x)=0$. After division by $NU$ the next two terms reduce to $1/b+1/c=1/t$ and $1/b^2+1/c^2=1/t^2$. The coefficient of $D_{N-4}$ after division by $N$ is even because of $N-2$. For $G$, $D_{N+1}(x)=U$ and $D_N(x)=0$, and the remaining corrections are divisible by $N$. Here the omitted tail is also divisible by $N$: for even $\ell\ge6$ factor $N(N+1)/(\ell(\ell-1))$ out of $\binom{N+1}\ell$, leaving the bound $a+\ell-1-v(\ell)\ge a+3$. Finally (3) gives $t(b^{-3}+c^{-3})=(t+1)/t^2$.
\end{proof}

\begin{lemma}\label{outer}
Let $\alpha=x+u$ be a critical point with $d=v(u)>0$. If $d<1/2$, then $d=1/k$ with $k=2^i$, $2\le i<a$, and for $L=a-i+1$,
\[
 v(G(\alpha)-[U_0])=L<a,\qquad
 \res{\frac{G(\alpha)-[U_0]}{2^LU}}=t^k. \tag{12}
\]
If $d\ge1/2$, including $u=0$, then $v(G(\alpha)-[U_0])\ge a$.
\end{lemma}
\begin{proof}
Expand at $y=x$. In $H(x+u)$ the constant and linear terms have valuations at least $a$ and $a+d$. If $d<1/2$, the quadratic term has valuation $a-1+2d<a$. Among indices at least two the comparison in Lemma~\ref{distance} gives the stated $d$ and the two minimal indices $k,2k$. Dividing the critical equation by $2^LU$ and using (9) gives
\[
 Y+Y^2=0,\qquad Y=\res{(u/[t])^k/2}\ne0,
\]
since $v(u^k)=1$. Thus $Y=1$. For $G-[U_0]$ the constant term has valuation at least $a$, and the linear contribution at least $a+d$ because $g_1=(N+1)H(x)$. As before each nonpower $j\le M$, $j\ge2$, gives $a-l+jd>a-l+2^ld\ge L$ for $l=v(j(j-1))$, and $j>M$ gives $jd>M/k\ge L$. Therefore the normalized residue is $A_kY+A_{2k}Y^2=t^k$.

For $d\ge1/2$ and $2\le j\le M$ the bound is $a-l+j/2\ge a-l+2^{l-1}\ge a$. For $j>M$, $jd\ge(M+1)/2>a$. This proves both assertions.
\end{proof}

The value recovers $U_0$ by reduction. If its difference from $[U_0]$ has valuation below $a$, this determines $i$, and (12) determines $t$ by injectivity of Frobenius. Only the residue of $U$ enters the normalized expression. We may now restrict attention to $v(u)\ge1/2$.

\section{Quadratic extensions and the remaining integral classes}
Keep the center $x$ of Section~\ref{integral} and assume $v(u)\ge1/2$. Define $z=\overline{u^2/(2[t]^2)}$. The quotient is integral even though $u$ need not belong to $K$.

\begin{lemma}\label{z}
The residue $z$ satisfies
\[
 \begin{cases}
 z=(t+1)/t^2,& M=2,\\
 z^2+z=(t+1)/t^2,&M\ge4.
 \end{cases} \tag{13}
\]
For $M\ge4$ the two possibilities are $1/t$ and $(t+1)/t$.
\end{lemma}
\begin{proof}
Expand $H(x+u)/(NU)$. The constant term has the residue in (11) and the linear term has positive valuation. For $2\le j\le M$ the lower bound after division is $j/2-v(j)$. It is positive for odd $j$. For $j=2^il$ with $l$ odd and $i\ge1$ it is $2^{i-1}l-i$, which vanishes only for $l=1$ and $i=1,2$. For $j>M$ the bound is $j/2-a>0$. By (9) the terms of indices two and four give $z$ and $z^2$, respectively, as $N/2^a$ reduces to one. For $M=2$ the fourth term was already excluded. The two stated roots for $M\ge4$ satisfy the equation and differ by one.
\end{proof}

\begin{lemma}\label{conj}
If $t\ne1$, then $[K(\alpha):K]=2$. For the other conjugate $\alpha'=x+u'$ one has
\[
 v(\alpha'-\alpha)=1,\qquad \res{(\alpha'-\alpha)/2}=t+1.
\]
\end{lemma}
\begin{proof}
By (13) $z\ne0$, so $v(u)=1/2$. The value group of $K$ is integral, hence $\alpha\notin K$. All automorphisms over $K$ preserve the valuation and act trivially on the residue field since it is already algebraically closed. In particular they fix $x$ and preserve $b,z$. For two conjugate points the residues of $u^2/(2[t]^2)$ and $u'^2/(2[t]^2)$ coincide. It follows that
\[
 v\big((u'-u)^2\big)>1,
\]
since $v(u'^2-u^2)>1$ and $v(2u(u'-u))\ge2$. This last argument holds also for $z=0$ provided $v(u),v(u')\ge1/2$.

Write $D=\alpha'-\alpha\ne0$. By (11), $\delta=0$. Lemma~\ref{distance} and $v(D)>1/2$ give $v(D)=1$. Take $y=\alpha$ and divide the equation $H(\alpha+D)=0$ by $2h_2D$:
\[
 0=\frac{h_1}{2h_2}+\frac D2+
 \sum_{j\ge3}\frac{h_jD^{j-1}}{2h_2}.
\]
We have $v(2h_2)=a$. For $3\le j\le M$ each summand has valuation at least $j-1-v(j)>0$, and for $j>M$ at least $j-1-a\ge M-a>0$. By (9) and (11) the first term has residue $((t+1)/t^2)/(1/t^2)=t+1$. This proves the assertion about $D/2$.

Two different conjugates other than $\alpha$ would now differ by an element of valuation greater than one. Lemma~\ref{distance} excludes this since $\delta=0$ for the whole class. Separability identifies the degree with the number of conjugates, which must therefore be two.
\end{proof}

\begin{lemma}\label{invariants}
For $t\ne1$ and $v(u)\ge1/2$, the critical value determines both residues
\[
 J=\frac{t^2z}{(t+1)^2},\qquad W=\frac{(t+1)^3}{t^2}.
\]
\end{lemma}
\begin{proof}
Lemmas~\ref{distance} and \ref{conj} show that $G(\alpha')\ne G(\alpha)$. Consequently $K(G(\alpha))=K(\alpha)$, since this is a quadratic extension and the value is not fixed by conjugation. Put $S=u+u'$ and $P=uu'$ in $K$. Since $S=D+2u$ and $P=u^2+uD$, Lemma~\ref{conj} gives $\overline{S/2}=t+1$ and $\overline{P/2}=t^2z$.

The field is generated by a square root of $S^2-4P$, equivalently by a square root of $1-2A$ where $A=2P/S^2\in\OO$. If two such quadratic fields agree, the ratio of their radicands is a square $q^2$ in $K$. Indeed, writing one square root in the basis of the other, the mixed coefficient in its square must vanish, and the root does not belong to $K$. Then $\bar q=1$, so $q\in1+2\OO$ by discreteness and $q^2\equiv1\pmod4$. Hence the radicands agree modulo four and determine the same residue
\[
 J=\res{2P/S^2}=t^2z/(t+1)^2. \tag{14}
\]
By (10) the difference of conjugate values has valuation $a+1$. The unique term of least valuation is quadratic. After division by $2NU$ this gives
\[
 W=\res{\frac{G(\alpha')-G(\alpha)}{2NU}}
 =\res{(N+1)\frac{G_{N-1}(\alpha)}U(D/2)^2}
 =\frac{(t+1)^3}{t^2}. \tag{15}
\]
The common value determines its only other conjugate over $K$ and also the residue $U_0$ of $U$. Thus even different choices of centers give the same $W$ for equal values.
\end{proof}

\subsection{Recovering the class}
For $M=2$ we have $J=1/(t+1)$ by (13), which determines $t$. For $M\ge4$ substitution gives
\[
 \begin{array}{c|cc}
 z&J&J^2W\\\hline
 1/t&t/(t+1)^2&1/(t+1)\\
 (t+1)/t&t/(t+1)&t+1
 \end{array}
\]
The last column is injective within either row. If $t$ in the first row and $t'$ in the second give equal invariants, then $t'=t/(t+1)$. Equality of $J$ forces $t/(t+1)^2=t$, impossible for nonzero $t$ in characteristic two.

It remains to separate the class $t=1$. Here (11) gives $\delta>0$. Suppose a point $\alpha$ in this class and a point of the preceding quadratic type have a common value. Extend the nonidentity conjugation of the latter field to an automorphism $\sigma$ of the algebraic closure over $K$. It moves the common value and therefore moves $\alpha$. The estimate for $(u'-u)^2$ in Lemma~\ref{conj} applies even when $z=0$, giving $v(\sigma\alpha-\alpha)>1/2$. By Lemma~\ref{distance} this valuation equals $1+\delta$, and
\[
 v(G(\sigma\alpha)-G(\alpha))=a+1+3\delta>a+1.
\]
The quadratic pair with $t\ne1$ gives exactly $a+1$ for the same difference, a contradiction. Two points of the exceptional class already have the same $t$. Together with Lemma~\ref{outer} this recovers $t$ in every integral case. Reflecting if needed and applying Lemma~\ref{distance} proves the integral assertion of Theorem~\ref{main}.

\section{Critical points of negative valuation}
\begin{lemma}\label{layers}
For $k=2^s$, $0\le s<a$, exactly $k$ roots $\alpha$ of $H$ have valuation $-1/k$. These exhaust the nonintegral roots. They satisfy $\overline{\alpha^{-k}/2}=1$ and $v(G(\alpha))=-N/k$.
\end{lemma}
\begin{proof}
Recall $e_\ell=G_\ell(0)$. We have $e_0=0$, $e_1=1$ and $e_\ell$ is a unit for positive even $\ell$ by (3). For odd $\ell>1$, reflection and $E_{\ell-1}(0)+E_{\ell-1}(1)=0$ give $e_\ell=0$. Now
\[
 Y^NH(1/Y)=\sum_{\ell=1}^N\binom N\ell e_\ell Y^\ell.
\]
For $1\le\ell\le M$ the nonzero coefficients have valuations $a-v(\ell)$. The segments between $(2^s,a-s)$ and $(2^{s+1},a-s-1)$ have slopes $-1/2^s$. At every interior integer $v(\ell)<s$, placing the coefficient strictly above the segment. All subsequent valuations are nonnegative. The Newton polygon theorem therefore gives the stated layers from all negative slopes, excluding the root $Y=0$.

At $Y=1/\alpha$ only indices $k,2k$ are minimal, both of valuation $a-s+1$. Their coefficients reduce to one after removing their respective powers of two. Dividing by the term of index $k$ yields $\overline{Y^k/2}=1$. Consequently the ratio of two roots in the same layer reduces to one by injectivity of the $k$-th power map. The leading coefficient of $G$ is the unit $N+1$ and all lower coefficients are integral. Thus the leading term dominates at every point of negative valuation.
\end{proof}

The values separate different layers and also separate the nonintegral roots from the integral ones. The layer $k=1$ consists of $1/2$ by reflection and uniqueness. For $k\ge2$ take $\beta=\alpha(1+z)\ne\alpha$ in the same layer, $d=v(z)>0$. In this section $h_j,g_j$ denote the coefficients of $Z^j$ in
\[
 \mathcal H(Z)=\alpha^{-N}H(\alpha(1+Z)),\qquad
 \mathcal G(Z)=\alpha^{-N-1}G(\alpha(1+Z)).
\]

\begin{lemma}\label{normalized}
For $1\le j\le k$ put $i=v(j)$. The first formula below is valid in this range and the second for all larger indices:
\[
 v(h_j)=a-i+2^i/k,\qquad
 v(h_j)\ge a-s+1\ \text{for }j>k. \tag{16}
\]
\end{lemma}
\begin{proof}
The Taylor expansion gives
\[
 h_j=\binom Nj\sum_{\ell=1}^{N-j}\binom{N-j}{\ell}e_\ell\alpha^{-\ell}.
\]
For $j\le k$ we have $v(N-j)=i<a$ and $N-j\ge k$. If $\ell<2^i$ the inner binomial coefficient is even, giving at least $1+\ell/k>2^i/k$. At $\ell=2^i$ the coefficient is odd, since the corresponding binary digit of $N-j$ is one, and $e_{2^i}$ is a unit. For $\ell>2^i$ we already have $\ell/k>2^i/k$. This proves the equality by uniqueness of the minimum and $v\binom Nj=a-i$. For $j>k$ rewrite each summand including the outer factor as $\binom N\ell e_\ell\alpha^{-\ell}\binom{N-\ell}j$. The first three factors have combined valuation at least the minimum in Lemma~\ref{layers}, proving the inequality.
\end{proof}

\begin{proposition}
Two distinct points in the same nonintegral layer can have equal values only if $\beta=1-\alpha$.
\end{proposition}
\begin{proof}
We have $h_0=g_1=0$ and $\mathcal G'=(N+1)\mathcal H$. In $\mathcal H(z)=0$ the terms of indices $j>k$ have valuations at least $a-s+1+jd>a-s+1+kd$, the latter being the valuation at $k$. For $j\le k$ and $j>2^i$ with $i=v(j)$, (16) gives an excess of $(j-2^i)d>0$ over the term at $2^i$. Thus the candidates are
\[
 a-i+2^i(1/k+d)\qquad (0\le i\le s).
\]
Successive differences are $-1+2^i(1/k+d)$ and strictly increase. A repeated minimum requires $d=1/j-1/k$ for $j\in\{1,2,4,\ldots,k/2\}$. Only indices $j,2j$ attain it.

\smallskip\noindent\emph{First case: $j<k/2$.}
Then $1/(2j)<d<1/j$. For even $2\le l\le N$ we have
\[
 g_l=\binom{N+1}l\alpha^{-(N+1-l)}G_{N+1-l}(\alpha).
\]
The index $N+1-l$ is odd. Its leading coefficient is a unit, hence the leading term dominates, giving
\[
 v(g_l)=v\binom{N+1}{l}+1/k\ \ge\ a-v(l)+1/k .
\]
Here $\binom{N+1}l=\frac{N(N+1)}{l(l-1)}\binom{N-1}{l-2}$ and equality holds for $l\le M$. At $l=2^i$ the bounds including $z^l$ have successive differences $-1+2^id$. Thus the unique minimum among even terms occurs at $l=2j\le k$, where the bound is attained. For $l>2^{v(l)}$ the bound strictly exceeds that for $2^{v(l)}$.

For odd $l\ge3$ we have $lg_l=(N+1)h_{l-1}$. If $l-1\le k$, put $q=2^{v(l-1)}\ge2$. By (16) the valuation of the term at $l$ exceeds that at $q$ by
\[
 (q-1)/k+(l-q)d>0.
\]
If $l-1>k$, its excess over the term at $k$ is at least $1-1/k+(l-k)d>0$. Therefore $\mathcal G(z)-\mathcal G(0)$ has a unique minimal term and the values are different.

\smallskip\noindent\emph{Second case: $j=k/2$.}
Now $d=1/k$ and $B=\beta-\alpha$ is a unit. In $\mathcal H(B/\alpha)=0$ only indices $k/2,k$ are minimal. Divide by the first of these terms and reduce to obtain
\[
 1+\lambda\bar B^{k/2}=0,\qquad
 \lambda=\overline{h_k/(h_{k/2}\alpha^{k/2})}\ne0.
\]
The coefficient depends only on $\alpha$ and the nonzero solution is unique. The reflected point $1-\alpha$ belongs to this layer and gives $B=1-2\alpha$ of residue one, since $1-1/k>0$. Thus $\bar B=1$ and $v(1-\beta-\alpha)>0$. Unless $1-\beta=\alpha$, the relative displacement of $1-\beta$ from $\alpha$ has valuation strictly greater than $1/k$. This is the first case, which excludes equal values. Since $G(1-\beta)=G(\beta)$, equality forces $\beta=1-\alpha$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{main}]
Section~\ref{cert} settles odd degrees. For even degrees the integral comparison and Lemma~\ref{layers} reduce every possible additional equality to the preceding proposition. Reflection gives the converse. The explicit formulas for degrees five and six and the derivative identity complete all multiplicity assertions.
\end{proof}

\section{Fibers and discriminants}\label{fibres}
\begin{corollary}\label{half}
There is a unique monic $Q_n\in\Q[Z]$ with
\[
 E_{2n}(X)=Q_n((X-1/2)^2).
\]
For every $n\ge1$, $Q_n'(0)\ne0$ and $Q_n(0)$ is a regular value of $Q_n$. For $n\ge2$ the polynomial $Q_n$ is Morse except for $Q_3(Z)=1+(Z-5/4)^3$.
\end{corollary}
\begin{proof}
The translate $E_{2n}(X+1/2)$ is even, which gives existence and uniqueness. Differentiating the identity gives $E_{2n}'(X)=2(X-1/2)Q_n'((X-1/2)^2)$. The center is always simple as a critical point, hence $Q_n'(0)\ne0$. At a nonzero argument of $Q_n$ the two lifts under squaring are distinct and local multiplicities are preserved. A critical point over $Q_n(0)$ would give a coincidence with the center. Two distinct critical points with equal values downstairs would give a coincidence between different reflection pairs upstairs. Theorem~\ref{main} excludes both. It also proves simplicity except at $n=3$, where the formula follows from $E_6=1+L^3$.
\end{proof}

\begin{corollary}\label{simple}
Let $s_m(c)$ count the distinct simple roots of $E_m(X)-c$. Then
\[
 \min_{c\in\C}s_m(c)=
 \begin{cases}
 m-2 & m\ge3\text{ odd},\ m\ne5,\\
 m-4 & m\ge4\text{ even},\ m\ne6,\\
 1 & m=5,\\
 0 & m=2,6.
 \end{cases}
\]
For $m\ge7$ these bounds are attained at every critical value in odd degree and every noncentral critical value in even degree.
\end{corollary}
\begin{proof}
A regular fiber has $m$ simple points. A simple critical point gives a double root and removes two from the simple-root count. In odd degree other than five exactly one such point lies over each critical value. In even degree other than six the center gives one double root and each other critical value gives two. A noncentral pair exists when $m\ge4$ in this case. For $m=5$ the fiber at zero has two double roots and one simple root, and the other critical fibers have one double root each. At $m=6$ the fiber at one consists of two triple roots and the center gives a single double root in its fiber. The quadratic has just the central double root over its critical value.
\end{proof}

\begin{corollary}\label{disc}
For monic $f$ of degree $d\ge2$ write $\Delta_f(T)=\disc_X(f(X)-T)$. Up to nonzero rational constants the following identities hold:
\[
\begin{aligned}
 \Delta_{E_{2n}}(T)&\doteq(T-Q_n(0))\Delta_{Q_n}(T)^2,\\
 \Delta_{E_5}(T)&\doteq T^2(T^2-1/4),\\
 \Delta_{E_6}(T)&\doteq(T-1)^4(T+61/64).
\end{aligned}
\]
Here $\Delta_{Q_1}=1$. For odd $m\ge3$, $m\ne5$, $\Delta_{E_m}$ is squarefree. For $n\ne3$, $\Delta_{Q_n}$ is squarefree and coprime to $T-Q_n(0)$.
\end{corollary}
\begin{proof}
The resultant formula gives
\[
 \Delta_f(T)=(-1)^{d(d-1)/2}d^d
 \prod_{f'(\gamma)=0}(f(\gamma)-T),
\]
with the roots of $f'$ repeated according to multiplicity. Apply Theorem~\ref{main} and Corollary~\ref{half}. Each root of $Q_n'$ contributes twice its multiplicity upstairs and the central point contributes once.
\end{proof}

\begin{corollary}
For $f=E_m$ of odd degree $m\ge3$ other than five, or $f=Q_n$ with $n\ge2$, every critical point $\alpha$ satisfies $\Q(\alpha)=\Q(f(\alpha))$. The Galois action on the distinct critical points agrees with that on the distinct critical values under evaluation. For $E_{2n}$ at any critical point $\beta$ we have
\[
 \Q(E_{2n}(\beta))=\Q((\beta-1/2)^2).
\]
\end{corollary}
\begin{proof}
Evaluation is Galois equivariant and injective on the indicated critical sets, including the singleton for $Q_3$. Thus a point and its value have the same stabilizer in a common finite Galois extension. For the last assertion apply this to $Q_n$ away from the center. At the center both fields are rational.
\end{proof}

\section{Monodromy and decomposition}
By geometric monodromy we mean the Galois group of $f(X)-T$ over $\C(T)$ acting on its roots. The arithmetic group refers to $\Q(T)$.

\begin{theorem}\label{mono}
The geometric monodromy of every odd $E_m$ with $m\ge3$ is $S_m$, including $m=5$. For $Q_n$ it is $S_n$ except at $n=3$, where it is $C_3$. For even degrees it is
\[
 \operatorname{Mon}_{\C}(E_{2n})=
 \begin{cases}
 C_2^n\rtimes S_n& n\ne3,\\
 C_2^3\rtimes C_3& n=3.
 \end{cases}
\]
The actions on the factors of $C_2^n$ are the natural permutation actions. The arithmetic groups are $S_m$ in odd degree, $S_n$ for every $Q_n$ and $C_2\wr S_n$ for every $E_{2n}$.
\end{theorem}
\begin{proof}
Over the complement of the finite branch values the complex polynomial gives a connected covering, since the source is a plane with finitely many points removed. The resulting transitive permutation group is generated by loops around those values, and is the geometric Galois group by the monodromy correspondence. For a Morse polynomial each loop acts by one transposition. The graph with these transpositions as edges is connected by transitivity, so they generate the symmetric group. This proves the Morse cases. For $E_5$ the fiber over $1/2$ still gives a transposition. A transitive group of prime degree is primitive since block sizes divide the degree. The graph of all conjugates of this transposition has components forming a block system and contains an edge. Hence it is connected and gives $S_5$.

For $Q_3$ the roots are $5/4+\zeta\sqrt[3]{T-1}$ for $\zeta^3=1$. The geometric group is cyclic of order three by the valuation at $T=1$. Over $\Q(T)$ the splitting field also contains a primitive cube root of unity, obtained by a ratio after subtracting $5/4$. The extension has degree six by Eisenstein over $\Q(\zeta_3)[T]$ at $T-1$, giving $S_3$. The linear $Q_1$ has trivial group.

In even degree the roots lie in pairs indexed by roots of $Q_n(Z)-T$. The induced group on pairs is the full group of $Q_n$, since its splitting field is a Galois subextension and restriction is surjective. A loop about $Q_n(0)$ interchanges exactly the two members of a single pair: the center has local degree two and every other point of the fiber is unramified by Corollary~\ref{half}. Conjugation by elements transitive on pairs gives all individual flips. They generate the entire kernel allowed by the pair partition. This proves the geometric formulas by counting orders. The arithmetic group contains the geometric group and preserves the same rationally defined pairing. Its projection is the arithmetic group of $Q_n$, so the same kernel argument gives the last assertion.
\end{proof}

\begin{corollary}[Decompositions, cf.\ \cite{KRak}]
Over $\C$ every odd $E_m$ and every $Q_n$ of degree at least two is indecomposable. If $E_{2n}=A\circ B$ with both degrees greater than one, then $B(X)=a(X-1/2)^2+b$ with $a\ne0$, and $A(Z)=Q_n((Z-b)/a)$.
\end{corollary}
\begin{proof}
A decomposition gives a partition of the generic roots by their $B$-values with blocks of size $\deg B$, preserved by monodromy. The symmetric groups and the cyclic group of prime degree three are primitive. For $E_{2n}$ a block of size greater than one containing a point must contain its mate: otherwise the individual flip fixes a second point of the block but moves the block, which is impossible. Thus the blocks are unions of pairs. Primitivity on pairs forces every proper such block to be a single pair. Hence $\deg B=2$ and $B(X)=B(1-X)$ on a generic root, which is transcendental over $\C$, so this is a polynomial identity. Completing the square and substituting gives the result.
\end{proof}

\section{Difference curves and uniqueness}\label{geometry}
For a polynomial $f$ put $R_f(U,V)=(f(U)-f(V))/(U-V)$, and for $n\ge2$ put
\[
 W_n(X,Y)=R_{Q_n}((X-1/2)^2,(Y-1/2)^2).
\]
We have the polynomial identity
\[
 E_{2n}(X)-E_{2n}(Y)=(X-Y)(X+Y-1)W_n(X,Y).
\]

\begin{theorem}\label{curves}
If $f$ is Morse of degree $d\ge2$, the projective plane closure of $R_f=0$ is smooth and geometrically irreducible of genus $(d-2)(d-3)/2$. This applies to $E_m$ for odd $m\ge3$, $m\ne5$, and to $Q_n$ for $n\ge2$, $n\ne3$. For the latter indices $W_n=0$ also has smooth geometrically irreducible projective closure, of genus $(2n-3)(n-2)$.
\end{theorem}
\begin{proof}
Off the diagonal at a zero of $R_f$ the two derivatives are $f'(U)/(U-V)$ and $-f'(V)/(U-V)$. Both cannot vanish by separation of critical values. On the diagonal $R_f(z,z)=f'(z)$ and both partial derivatives are $f''(z)/2$ by Taylor expansion. They are nonzero at a diagonal zero.

Write $x=X-1/2$, $y=Y-1/2$. Where $xy\ne0$ the map to $(x^2,y^2)$ has invertible differential. At the origin $R_{Q_n}(0,0)=Q_n'(0)\ne0$. If $x=0$, $y\ne0$ and $Q_n(y^2)=Q_n(0)$, regularity gives $Q_n'(y^2)\ne0$, so $2y\,\partial_V R_{Q_n}(0,y^2)\ne0$. Interchanging the coordinates treats the other axis.

The leading forms, up to scalars, are $(U^d-V^d)/(U-V)$ and $(X^{2n}-Y^{2n})/(X^2-Y^2)$. Their roots on the line at infinity are simple since the slopes are the $d$-th roots of unity other than one and the $2n$-th roots other than $\pm1$, respectively. This proves smoothness there. A repeated component gives singular points, and two different plane components of positive degree intersect by B\'ezout, also giving a singularity. Thus the curves are geometrically irreducible. The smooth plane genus formula for degrees $d-1$ and $2n-2$ gives the claimed genera \cite{H}.
\end{proof}

\paragraph{The exceptional curves.}
For $E_5$ the residual quartic is irreducible. Indeed the stabilizer of a generic root in $S_5$ acts transitively on the other four, so $R_{E_5}(X,Y)$ is irreducible over $\C(Y)$ and then over $\C[Y]$ by monicity in $X$. The preceding derivative test locates exactly two singularities, the two orderings of the roots of $L$. At either point the numerator has quadratic part $(E_5''(\alpha)u^2-E_5''(\beta)v^2)/2$ in local coordinates, a product of two distinct linear forms, and the denominator is a unit. These ordinary nodes each lower the arithmetic genus by one, giving normalization genus $3-2=1$ by the plane curve genus formula \cite{H}. For $E_6$ the residual factor is
\[
 W_3(X,Y)=\prod_{\zeta^3=1,\ \zeta\ne1}(L(X)-\zeta L(Y)).
\]
Each factor is a smooth conic after homogenization: in centered coordinates its diagonal coefficients are $1,-\zeta,5(\zeta-1)/4$, all nonzero.

\begin{corollary}
Over a fixed number field $L_0$ the following sets of pairs in $L_0^2$ are finite, without a denominator restriction:
\begin{enumerate}
\item $E_m(x)=E_m(y)$, $x\ne y$, for odd $m\ge7$.
\item $Q_n(x)=Q_n(y)$, $x\ne y$, for $n\ge5$.
\item $E_{2n}(x)=E_{2n}(y)$, $x\ne y$, $x+y\ne1$, for $n\ge4$.
\end{enumerate}
For nonconstant meromorphic functions $x,y$ on $\C$ in these same degree ranges, the first two identities force $x=y$, and the third forces $x=y$ or $x+y=1$.
\end{corollary}
\begin{proof}
After removal of the indicated linear factors each pair lies on a curve of genus greater than one by Theorem~\ref{curves}. Faltings' theorem \cite{F} gives finiteness. For meromorphic functions the product identity holds in a field. Unless a linear factor vanishes identically we obtain a nonconstant holomorphic map to the residual projective curve. At poles multiply the three homogeneous coordinates by a local parameter to the largest pole order to extend the map. By uniformization the universal cover of the curve is the disk. The map lifts since $\C$ is simply connected, and Liouville's theorem makes the lift constant. This contradiction proves uniqueness. See also \cite{Fu} for the general theory of uniqueness polynomials.
\end{proof}

\section{Arithmetic applications}\label{applications}
\subsection{Equations in separated variables}
Let $F$ be a number field, $S$ a finite set of places containing the Archimedean places, and $\mathcal O_S$ its ring of $S$-integers. Bounded denominator means that both coordinates become $S$-integral after multiplication by the same fixed $0\ne d\in\mathcal O_S$.

\begin{corollary}
Let $f$ be $E_m$ with odd $m\ge3$, $m\ne5$, or $Q_n$ with $n\ge4$. Suppose $g\in F[X]$ has degree at least three and has at least two distinct critical points, with different values at any two distinct critical points. Then $f(x)=g(y)$ has infinitely many solutions in $F^2$ with bounded denominator for some $d$ if and only if $f(X)=g(aX+b)$ with $a\in F^\times$, $b\in F$.
\end{corollary}
\begin{proof}
Theorem~\ref{main} and Corollary~\ref{half} give the same critical-point conditions on $f$. These conditions hold over $\overline F$ because they are algebraic. Apply \cite[Theorem 1.1]{KT}. For the converse take $x\in\mathcal O_S$, $y=ax+b$ and clear the two denominators once.
\end{proof}

The next assertion uses the version of \cite[Theorem 4.2]{KT} for simple critical points. It treats the full even polynomials directly. The degree-six exclusion concerns this application of that theorem.

\begin{theorem}\label{different}
Let $3\le m<n$ with $m,n\ne6$. For any fixed $0\ne d\in\mathcal O_S$ there are only finitely many $(x,y)\in F^2$ such that
\[
 E_m(x)=E_n(y),\qquad dx,dy\in\mathcal O_S.
\]
\end{theorem}
\begin{proof}
By Theorem~\ref{main} both polynomials have simple critical points and each value occurs at most twice among them. Thus \cite[Theorem 4.2, second assertion]{KT} gives finiteness unless either the smaller polynomial is indecomposable and the larger is its composition with a quadratic, or the two polynomials have one of the simultaneous Dickson forms in (4.6) of that reference.

\paragraph{Quadratic composition.}
In the first case $n=2m$ and $m$ must be odd by the even decomposition. If $E_{2m}=E_m\circ\nu$ with $\deg\nu=2$, the decomposition corollary gives $Q_m(Z)=E_m(aZ+b)$ for $a\ne0$. An odd-degree Euler polynomial is odd around $1/2$. Consequently translating the variable of $Q_m$ to eliminate its term of degree $m-1$ would make it odd. Indeed the translating constant is unique by monicity and characteristic zero, and the center of the affine transform must accomplish that elimination.

We compute the next coefficient of even degree. Write
\[
 Q_m(Z)=Z^m+A Z^{m-1}+B Z^{m-2}+C Z^{m-3}+\cdots .
\]
The generating series at $1/2$ equals $1/\cosh(z/2)$, whose coefficients in exponential notation at indices $2,4,6$ are $-1/4,5/16,-61/64$. Expansion at the center thus gives
\[
 A=-\frac14\binom{2m}2,\quad B=\frac5{16}\binom{2m}4,\quad
 C=-\frac{61}{64}\binom{2m}6.
\]
Putting $h=A/m$ and expanding the four leading terms gives
\[
\begin{aligned}
 \relax[Z^{m-3}]Q_m(Z-h)
 &=C-(m-2)hB+\binom{m-1}2 h^2 A-\binom m3h^3\\
 &=-\frac{m(m-1)(m-2)(2m-1)(4m^2-31m+45)}{360}.
\end{aligned}
\]
The quadratic factor has discriminant $241$, which is not a square. The coefficient is therefore nonzero, contrary to oddness about the translated center.

\paragraph{Dickson pairs.}
The remaining degree pairs are $(3,4),(3,5),(4,5)$. In each case the Dickson forms in \cite[(4.6)]{KT} have a common set of two critical values. To see this, write the degrees as $i,j$ and the two inner polynomials as $D_i(X,a^j),D_j(X,a^i)$ with $a\ne0$, up to invertible affine changes of input. For $b\ne0$ the defining identity
\[
 D_l(u+b/u,b)=u^l+(b/u)^l
\]
gives the two critical values $\pm2b^{l/2}$ for $l=3,4,5$. Indeed, set $u=\sqrt b\,e^{\pi i_0 k/l}$ with $i_0^2=-1$ and $1\le k<l$. The right side has zero derivative in $u$, the inner argument has nonzero derivative, and the $l-1$ arguments $2\sqrt b\cos(\pi k/l)$ are distinct. Both signs occur. The two sets therefore agree for the indicated powers of $a$, and the common affine change of output preserves agreement.

But $E_5$ has three critical values. For the remaining pair, $E_3$ has values $\{-1/4,1/4\}$ at $0,1$ and $E_4$ has values $\{-1/4,5/16\}$ since $E_4=L(L+1)$. These sets differ. This exhausts the exceptions.
\end{proof}

\subsection{Alternating sums of powers}
For $m\ge1$ and integers $N\ge0$ put $A_m(N)=\sum_{j=1}^N(-1)^j j^m$. Telescoping $2j^m=E_m(j+1)+E_m(j)$ and using $E_m(1)=-E_m(0)$ gives
\[
 A_m(N)=\frac{E_m(0)+(-1)^N E_m(N+1)}2.
\]
There are two polynomial continuations, one on each parity class. For $\epsilon\in\{0,1\}$ the continuation in the variable $h$ with $N=2h+\epsilon$ is
\[
 A_{m,\epsilon}(h)=\frac{E_m(0)+(-1)^\epsilon E_m(2h+\epsilon+1)}2 .
\]
\begin{corollary}
Both parity polynomials have the critical multiplicities and fiber counts of $E_m$, after the indicated affine changes. For even $m=2n$ the continuations in $Y=N(N+1)/2$ are $(-1)^\epsilon Q_n(2Y+1/4)/2$. They are Morse for $n\ge2$, $n\ne3$. If $m,n\ge7$ are distinct, $A_m(N)=A_n(M)$ has only finitely many solutions in nonnegative integers.
\end{corollary}
\begin{proof}
Affine changes of input and output preserve local degrees and equality of values. For even $m$ use $E_{2n}(0)=0$ and $(N+1/2)^2=2Y+1/4$. For the finiteness assertion fix both parities and apply the second assertion of \cite[Theorem 4.2]{KT} to the two parity polynomials. The small Dickson pairs are impossible. In the quadratic case the smaller degree, say $m$, is odd by indecomposability, and $n=2m$. Undoing the affine changes would express $E_{2m}$ as an affine output transform of $E_m$ composed with a quadratic. The same block argument forces the quadratic to be affine in $(X-1/2)^2$. After centering, $Q_m$ would be odd up to an additive constant. Since $m-3>0$ is even, the nonzero coefficient computed in Theorem~\ref{different} still rules this out. Taking the union over the four parity pairs proves the assertion.
\end{proof}

\subsection{Simultaneous irreducible translates}
\begin{corollary}
Let $f$ be $E_m$ for odd $m\ge3$, $m\ne5$, or $Q_n$ for $n\ge2$, $n\ne3$. Set $d=\deg f$ and fix $k\ge1$. For all sufficiently large primes $p$ and distinct $h_1,\ldots,h_k\in\F_p$,
\[
 \#\{a\in\F_p:\bar f(X)+a+h_i\text{ is irreducible for every }i\}
 =p/d^k+O_{d,k}(\sqrt p).
\]
\end{corollary}
\begin{proof}
Here the bar denotes reduction at $p$. The polynomial is monic and Morse. The discriminants of $f'$ and of $\Delta_f$ are nonzero by Corollary~\ref{disc}, with discriminant one for a linear polynomial. Exclude primes at most $d$, primes dividing coefficient denominators and primes where the leading coefficients or these discriminants fail to be units. Reduction preserves degrees and the Morse property at all remaining primes. Apply Kurlberg and Rosenzweig \cite[Theorem 1]{KR} to the reduced polynomial and the distinct shifts.
\end{proof}

\clearpage
\section{Checks independent of the proof}\label{tests}
The finite certificate used in the proof is the one in Section~\ref{cert}. The following tests check formulas and specific degrees by other methods.

\paragraph{Lift digits.}
In the same unramified ring of degree six, \texttt{Extra-Digit-Checks.py} takes all even $r$ from 6 through 124 and additionally $128,192,256,360,512,864,1024,1536$. For each $b\ne0,1$ with $b^{r-3}=(b+1)^{r-3}$ it computes a critical lift modulo four and verifies (6) and (7). Teichm\"uller lifts are obtained by twelve squarings: the residue is fixed since $6\mid12$, and the principal unit factor becomes one at the required precision of at most twelve bits. The lift modulo four suffices by the Taylor bound in Section~\ref{cert}. The numerator in (7) is evaluated modulo $2^{v(r)+2}$ and divisibility by $2^{v(r)+1}$ is checked before extracting the residue. The odd part of $r$ reduces to one. All 330 pairs passed.

\paragraph{Rational discriminants.}
For $f=E_m$, \texttt{Check-Discriminants.py} verifies the difference and derivative identities and computes
\[
 \Delta_m(T)=\operatorname{disc}_X(f(X)-T)
 =(-1)^{m(m-1)/2}\operatorname{Res}_X(f(X)-T,f'(X))
\]
By the product formula this has degree $m-1$. From the values $v_i=\Delta_m(i)$ for $0\le i<m$ it reconstructs $\sum_{j=0}^{m-1}(\nabla^j v_0)\binom Tj$ with $\nabla v_i=v_{i+1}-v_i$. It checks the extra arguments $-1,m$. With $h=\deg\gcd(f',f'')$, $d=\deg\Delta_m$, $q=\deg\gcd(\Delta_m,\Delta_m')$ the results over $\Q$ are
\begin{center}
\small
\begin{tabular}{@{}lccc@{}}
\toprule
Degrees & $h$ & $d$ & $q$\\\midrule
Odd $3$ through $61$ except $5$, and $107,109$ & 0 & $m-1$ & 0\\
Even $2$ through $60$ except $6$, and $64,96,108,128$ & 0 & $m-1$ & $m/2-1$\\
$5$ & 0 & 4 & 1\\
$6$ & 2 & 5 & 3\\\bottomrule
\end{tabular}
\end{center}
For even $m\ne6$ the gcd was also checked to be squarefree and $f(1/2)$ to be a simple root of $\Delta_m$. The first candidate in Section~\ref{cert} corresponds to $m=107$. All 107 rational coefficients of its discriminant are supplied in \texttt{Disc-E107.log}, with the exponent first on each line. At $m=359$ the discriminant computation was performed only modulo $1009$, giving degree $358$ and $q=0$.

\paragraph{An independent rank calculation.}
For $m=107,359$, \texttt{Check-Quotient.py} reconstructs $f$ modulo $1009$ by solving $f(X+1)+f(X)=2X^m$ in descending degrees. The diagonal coefficient is two. It checks squarefreeness of $f'$ and computes the rank of $1,f,\ldots,f^{m-2}$ in $\F_{1009}[X]/(f')$ by elimination. The ranks are $106,358$, respectively. Over the algebraic closure, evaluation at the distinct roots of $f'$ identifies the matrix with a Vandermonde matrix in the critical values. Full rank proves their distinctness. The rank conclusion lifts to characteristic zero since $1009\nmid 2m$, so reduction of the quotient calculation is defined and a nonzero determinant modulo $1009$ cannot come from zero over $\Q$.

\clearpage
\section*{Reproducibility and use of tools}
The source archive contains the scripts and expected outputs in \texttt{anc/}. The finite proof certificate is also reproduced in the appendix. It uses only standard Python integer arithmetic. The supplemental rational discriminant calculations use \texttt{python-flint} 0.9.0. 

The author directed the research and proposed the underlying method. OpenAI's ChatGPT assisted extensively in developing and checking the arguments, searching the literature, writing the verification scripts and preparing the manuscript.

\clearpage
\appendix
\section{Executable certificate}
Run the following as \texttt{python Euler-Dyadic-Certificate.py} with Python 3.9 or later and assertions enabled. Here \texttt{\^{}} denotes bitwise exclusive or. The variable \texttt{m} in the final loop is the modulus $2^{v(r)+3}$. The two pages of code form a single file.
\begingroup
\footnotesize
\begin{verbatim}
"""Exact finite certificate for the odd Euler critical-value argument.
Run with Python 3.9+ without -O. No external dependencies.
The unbounded part (periodicity after normalization) is proved separately.
"""
from math import comb
if not __debug__:
    raise RuntimeError("Run without -O")

# F_64 = F_2[T]/(T^6+T+1), masks in increasing order of degree.
def mul(a,b):
    c=0
    while b:
        if b&1: c ^= a
        a <<= 1
        if a & 64: a ^= 67
        b >>= 1
    return c

def pw(a,n):
    r=1
    for _ in range(n): r=mul(r,a)
    return r

assert all(pw(i,63)==1 for i in range(1,64))
roots=[x for x in range(64) if pw(x,6)^x^1==0]
assert len(roots)==6 and all(len({pw(t,2**j) for j in range(6)})==6 for t in roots)
def trace2(b): return mul(b,b)^b
B=[b for b in range(64) if trace2(b) in roots]
assert len(B)==12
candidates=[]
for b in B:
    t=trace2(b)
    for d in B:
        u=trace2(d)
        s=t^u
        if not s or pw(s,3)^s^1 or mul(t,u)!=s^pw(s,62): continue
        for r in range(63):
            if any(pw(v,(r-3)%63)!=pw(v^1,(r-3)%63) for v in (b,d)): continue
            if any(pw(b^j,r)!=pw(d^j,r) for j in (0,1)): continue
            candidates.append((b,d,r))
assert sorted(candidates)==sorted((b,pw(b,8),45) for b in B)
print('Ordered residue candidates (b,b-prime,r mod 63):', candidates)

# Integral ring modulo 2^k with the same defining polynomial.
def product(a,b,m):
    out=[0]*11
    for i,x in enumerate(a):
        for j,y in enumerate(b):
            out[i+j]+=x*y
    for i in range(10,5,-1):
        out[i-6]-=out[i]
        out[i-5]-=out[i]
    return [x%m for x in out[:6]]

\end{verbatim}
\clearpage
\noindent\textit{Executable certificate (continued)}
\begin{verbatim}
def lift(b):
    return [(b>>j)&1 for j in range(6)]

# g_j = G_j(0) from (1+exp(z))*sum g_j z^j/j! = 2z.
g=[0,1]
for k in range(2,361):
    q=-sum(comb(k,j)*g[j] for j in range(1,k))
    assert q%2==0
    g.append(q//2)

def G(r,x,m):
    y=[0]*6
    for j in range(1,r+1):
        y=product(y,x,m)
        y[0]=(y[0]+comb(r,j)*g[j])%m
    return y

def critical_lift(r,b):
    x=lift(b)
    val=G(r-1,x,4)
    assert all(i%2==0 for i in val)
    h=sum((i//2)<<j for j,i in enumerate(val))
    der=pw(b,(r-3)%63)
    correction=lift(mul(h,pw(der,62)))
    x=[i+2*j for i,j in zip(x,correction)]
    assert not any(G(r-1,x,4))
    return x

for r in (108,360):
    m=8*(r&-r)
    for b,d,_ in candidates:
        a=critical_lift(r,b)
        c=critical_lift(r,d)
        delta=[(x-y)%m for x,y in zip(G(r,a,m),G(r,c,m))]
        assert any(delta) and all(z%(m//2)==0 for z in delta)
        if b==38: print('r, modulus, lifts, delta:',r,m,a,c,delta)
    print('verified',len(candidates),'ordered cases for r =',r,'mod 504')
\end{verbatim}
\endgroup
\paragraph{Expected result.}
The twelve candidates have first entries
32, 33, 36, 37, 38, 39, 46, 47, 48, 49, 60 and 61.
For mask $38$ the difference vectors in order of increasing degree are
$(0,0,0,16,16,0)$ and $(32,0,0,0,0,0)$. Each progression passes twelve ordered tests.
\end{document}